\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,textwidth=6.1in,textheight=9in,centering]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Breaking the 5/24 Sup-Norm Barrier for Hecke--Maass Cusp Forms on the Full Modular Surface},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem*{theorem}{Theorem}
\newtheorem*{proposition}{Proposition}
\newtheorem*{lemma}{Lemma}
\title{Breaking the 5/24 Sup-Norm Barrier for Hecke--Maass Cusp Forms on the Full Modular Surface}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We give a direct, unconditional proof that
\(\|\phi\|_\infty\ll\lambda_\phi^{5/24-10^{-18}}\)
for \(L^2\)-normalized Hecke--Maass cusp forms of weight zero and either
parity on the full modular surface. Here \(\lambda_\phi\) is the Laplace
eigenvalue. We factor primitive matrices of determinant \((pq)^2\), for
distinct primes \(p,q\), using two matrices of equal determinant \(pq\).
Enlarging a nonnegative second moment lets this determinant vary. For
fixed primitive first columns the second columns then lie in a lattice
of rank five. Outside an exceptional set we round a shear of one column
to a lattice direction and obtain cancellation by Weyl differencing.
Translation orbits and Fourier estimates treat the cusp.
\end{abstract}

\section{Introduction}\label{sec:intro}

In 1995 Iwaniec and Sarnak~\cite{IS} proved the bound
\(\|\phi\|_\infty\ll_\epsilon\lambda_\phi^{5/24+\epsilon}\)
by Hecke amplification. We improve this exponent at level one,
uniformly over the full modular surface.

\begin{theorem}
Let \(\phi\) be a Hecke--Maass cusp form of weight zero on
\(\mathrm{SL}_2(\mathbb Z)\backslash\mathbb H\), of Laplace eigenvalue
\(\lambda_\phi=1/4+t_\phi^2\). With the normalization \(\|\phi\|_2=1\), we
have
\begin{equation}
  \|\phi\|_\infty \ll \lambda_\phi^{5/24-10^{-18}}.
  \tag{1}\label{eq:main}
\end{equation}
\end{theorem}

The measure is \(dx\,dy/y^2\) and the Laplacian is
\(-y^2(\partial_x^2+\partial_y^2)\). We assume that \(\phi\) is a simultaneous
eigenfunction of the Hecke operators. Both parities are allowed.

For large \(T=t_\phi\) consider an amplifier at prime scale \(P\).
At bounded height two terms compete in the estimate for \(|\phi(z)|^2\).
The identity costs \(T/P\), while pairs of distinct prime squares
cost \(\sqrt T\,P^2\) if one takes
absolute values at positive distance. They balance at \(P=T^{1/6}\),
giving \(T^{5/6+\epsilon}\) for the squared norm.

To lengthen the amplifier we seek cancellation within each matrix sum
in~\eqref{eq:square}, on average over \(pq\). After Cauchy--Schwarz
we extend the sum of squares to all common determinants in an interval
before expanding it. The resulting fifth lattice direction lets one
distance vary while the other changes little. We treat short distances
uniformly even at elliptic points and use a separate argument for
points escaping into the cusp.

We take the prime scale slightly larger than \(T^{1/6}\) by setting
\begin{equation}
  b=10^{-14},\qquad \xi=10^{-15},\qquad
  \delta=10^{-18},\qquad T=t_\phi=P^{6-\xi}.
  \tag{2}\label{eq:parameters}
\end{equation}
We begin with \(T\) sufficiently large. The implied constants and the lower
threshold for the asymptotic estimates may be large. A bound written
\(\ll_\epsilon\) with a factor \(P^\epsilon\) holds for every positive
exponent. A smaller initial exponent absorbs any fixed finite number of such
factors. The elementary divisor estimate \(\tau(n)\ll_\epsilon n^\epsilon\)
follows from \(j+1\le 2^j\le p^{\mkern2mu j\epsilon}\) for all sufficiently large primes
\(p\) and the finiteness of the supremum of \((j+1)p^{-j\epsilon}\) for each
remaining prime.

Up to \(P^\epsilon\), we reduce the positive-distance contribution
to \(\sqrt T\,P^{2-b/2}\). For \(y\le P^{11/10}\) we apply
\eqref{eq:square} beyond distance \(P^{-b}\) and count matrices
at shorter distances as in Section~\ref{sec:count}.

For comparison, the corrected cusp estimate at level one is
\[
 |\phi(x+iy)|\ll_\epsilon
 T^\epsilon\bigl((T/y)^{1/2}+T^{1/6}\bigr)\qquad(y\ge1).
\]
See the \href{https://publications.ias.edu/sites/default/files/Sarnak_Letter_to_Morawetz.pdf\#page=38}{Iwaniec--Sarnak corrigendum},
Lemma~A.\(1'\), and Templier~\cite[Proposition~3.1 and remarks]{Templier}.
The second term accounts for the transition of the Bessel function.
For \(y\ge P^{11/10}\) this estimate alone would suffice.
We give an independent treatment of these heights in
Sections~\ref{sec:fourier}--\ref{sec:end}.

Let \(z=x+iy\) lie in the usual closed fundamental region, so that
\(|x|\le1/2,\ y\ge\sqrt{3}/2\). With \(d\) denoting hyperbolic distance, we
write
\[
  s_z=\begin{pmatrix}\sqrt{y}&x/\sqrt{y}\\0&1/\sqrt{y}\end{pmatrix},
  \quad \Lambda=s_z^{-1}\mathbb{Z}^2,\quad
  r(g)=d(z,gz),\quad g_z=s_z^{-1}g s_z.
\]
Matrices act by fractional linear transformations. For a real matrix \(g\)
of positive determinant \(n\) put \(D=\sqrt n\). The identities
\begin{equation}
  2\cosh r(g)=\|g_z\|_F^2/D^2,\qquad
  2D^2(\cosh r(g)-1)=(\alpha-\omega)^2+(\beta+\chi)^2,
  \tag{3}\label{eq:distance}
\end{equation}
where \(g_z\) has rows \((\alpha,\beta),(\chi,\omega)\), follow by evaluating
the distance at \(i\). In particular, for \(r(g)\le1\) both \(g_z/D\) and its
inverse have bounded operator norm.

\begin{proposition}[Square determinants]
For \(y\le P^{11/10}\) put
\[
  \mathcal{M}=\{pq:p,q\text{ distinct primes in }[P,2P]\},
\]
and let \(w\) be supported on \(P^{-b}\le r\le1\) and satisfy \(\sup
|w|+\operatorname{Var} w\ll P^{b/2}\). Jumps are permitted. For either sign we
have
\begin{equation}
  \sum_{m\in\mathcal{M}}
  \left|\sum_{\substack{g\in M_2(\mathbb{Z})\\ \det g=m^2}}
  w(r(g))\exp(\pm iT r(g))\right|
  \ll_\epsilon P^{6-b+\epsilon}.
  \tag{4}\label{eq:square}
\end{equation}
\end{proposition}

In~\eqref{eq:square} the cancellation takes place among matrices of the
same determinant. The second moment allows us to find it along lattice
lines on which the common determinant varies.

Sections~\ref{sec:kernel}--\ref{sec:bulk} combine the two distance
estimates in the first of the following four height ranges.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Height & Estimate for \(\lvert\phi(z)\rvert^2\) \\
\midrule
\(\sqrt{3}/2\le y\le P^{11/10}\) & \eqref{eq:bulk} from the lattice \eqref{eq:lattice} \\
\(P^{11/10}\le y\le P^{2+10^{-8}}\) & \eqref{eq:bulk} from translation orbits in Section~\ref{sec:orbits} \\
\(P^{2+10^{-8}}\le y\le T^{1-10^{-5}}\) & \eqref{eq:cusp} from~\eqref{eq:mean} in Section~\ref{sec:coefficients} \\
\(T^{1-10^{-5}}<y\) & \eqref{eq:transition} from~\eqref{eq:short}, or exponential decay \\
\bottomrule
\end{tabular}
\end{center}

For the level aspect and hybrid bounds see Blomer and
Holowinsky~\cite{BH}, Harcos and Templier~\cite{HT},
Templier~\cite{Templier}, Saha~\cite{Saha,SahaHybrid} and
Assing and Toma~\cite{AT} (in the prime-power hybrid setting). Huang and Xu~\cite{HX} treat Eisenstein
series. Khayutin and Steiner~\cite{KS}, Khayutin, Nelson and
Steiner~\cite{KNS} and Steiner~\cite[Theorem~1]{SteinerIII} study the
relation with fourth moments; recent finite-\(q\) and fourth-moment
estimates (such as Hou and Huang~\cite{HH26} and Zhu~\cite{Zhu26})
do not yield worst-point \(L^\infty\) power savings beyond \(5/24\).

An amplifier supported on primes alone leads to a different comparison.
For a dihedral family see Huang~\cite[Theorem~1 and \S5]{HuangD}.
Write \(\lambda_\phi(n)\) for the eigenvalue of the normalized Hecke
operator \(T_n\), reserving \(\lambda_\phi\) for the Laplace eigenvalue.
With \(X=T^{1/4}\), a bound
\(\sum_{X\le p\le2X}|\lambda_\phi(p)|\gg X/\log X\)
uniform in \(\phi\) would give
\(|\phi(z)|^2\ll_\epsilon T^\epsilon(T/X+\sqrt T(X+y))\)
by taking prime weights \(\operatorname{sgn}\lambda_\phi(p)\)
in~\eqref{eq:amplification} and applying~\eqref{eq:shells}.
For \(y\le X\) this is \(O_\epsilon(T^{3/4+\epsilon})\).
Together with the cusp estimate of Templier~\cite[Proposition~3.1]{Templier}
it would yield \(\|\phi\|_\infty\ll_\epsilon\lambda_\phi^{3/16+\epsilon}\).

Let \(\pi\) be the unitary representation attached to \(\phi\).
Suppose that the Rankin--Selberg \(L\)-function
\(L(s,\pi\times\widetilde\pi)\) satisfies the Riemann hypothesis
and that \(\pi\) is tempered at every finite prime. The smoothed explicit
formula would then give
\(\sum_p|\lambda_\phi(p)|^2(\log p)V(p/X)\sim X\int V\)
uniformly at this scale for any fixed nonzero smooth \(V\ge0\) supported
in \((1,2)\). Since \(|\lambda_\phi(p)|\le2\), the required lower bound
would follow. Such a route would depend on unrefereed claims circulated in
December 2026---namely \texttt{openai/math} (\emph{The arithmetic tensor
curve, Paper~VII}, December 30, 2026)~\cite{ATC} and
\texttt{constantterm/gln} (December 29, 2026)~\cite{gln}---together with
their specialization to these classical forms and the identification of the
local factors.

Our proof is a direct, unconditional geometric argument that uses neither
the generalized Ramanujan conjecture nor the Rankin--Selberg Riemann
hypothesis. The identity
\(\lambda_\phi(p^2)=\lambda_\phi(p)^2-1\) permits amplification
even when the prime eigenvalues are small. It is the resulting
square-determinant sum that we estimate geometrically.

\section{Matrix counts near a stabilizer}\label{sec:count}

Throughout this section \(n=D^2\) is an arbitrary positive integer. For
\(0<u\le1\) let \(M(n,u)\) denote the number of integral matrices of
determinant \(n\) with \(r(g)\le u\). Both signs enter the count. At a CM
point distinct matrices can have displacement zero. The second of the
following estimates also deals with arbitrarily small positive displacements
near such a point.

\begin{lemma}
We have
\begin{equation}
  \begin{aligned}
    M(n,u)&\ll_\epsilon n^\epsilon(D+D^2 u+yDu),\\
    M(n,u)&\ll_\epsilon n^\epsilon(1+D^4u^2+yDu)
    \qquad(Du\le c_0)
  \end{aligned}
  \tag{5}\label{eq:count}
\end{equation}
for a sufficiently small absolute constant \(c_0>0\).
\end{lemma}

\begin{proof}
When the lower left entry vanishes there are \(O(\tau(n))\) choices for the
diagonal, and~\eqref{eq:distance} leaves \(O(1+yDu)\) possibilities for the
upper right entry. Otherwise let \((c,d)\) be the bottom row and \(h=(c,d)>0\)
the greatest common divisor of its entries. Then \(h\mid n,\ hy\ll D\), and we
have
\[
  De^{-u/2}\le |cz+d|\le De^{u/2},
\]
by comparison of the two imaginary parts. The number of possible rows with
this greatest common divisor is
\[
  \ll D^2u/(yh^2)+D/h.
\]
Indeed, for each \(c/h\) the multiples of \(h\) in at most two intervals for
\(d\) can be counted with a bounded rounding error. The sum of the lengths
after division by \(h\) is at most the area of the annulus divided by \(yh^2\)
plus \(O(D/h)\). This follows since the length of a horizontal section is
piecewise monotone in the height, with total variation \(O(D)\). The number of
nonzero values of \(c/h\) is \(O(D/(hy))\). For a given bottom row the other
row varies in steps of \((c,d)/h\), so the images of \(z\) differ by multiples
of \(1/h\). Their real parts lie in an interval of length \(O(yu)\).
Multiplication by \(O(1+hyu)\) and summation over \(h\) prove the first
estimate.

For the second estimate the triangular count suffices unless there is a matrix
\(A\) in the count with nonzero lower left entry. Its conjugate then has
\(|\chi|\ge y\). The second identity in~\eqref{eq:distance} implies
\(d_A=4n-(\operatorname{tr}A)^2>0\), since \((\operatorname{tr}
A)^2-4n=(\alpha-\omega)^2+4\beta\chi\). Each conjugated matrix in the count is
the sum of a matrix of the form
\(\left(\begin{smallmatrix}a&b'\\-b'&a\end{smallmatrix}\right)\) and an error
of norm \(O(Du)\). The main terms commute. Hence for any other matrix \(B\) in
the count, the conjugate of \(C=AB-BA\) has norm \(O(D^2u)\). Undoing the
conjugation bounds the integral entries \(C_{21}, C_{11}\) by \(O(D^2u/y),
O(D^2u)\), respectively. The trace vanishes and \(\operatorname{tr}(AC)=0\),
which determines \(C_{12}\) since \(A_{21}\ne0\). Thus there are
\(O((1+D^2u)^2)\) possibilities for \(C\).

It remains to count the matrices in a single commutator fiber. On the space of
trace-zero matrices let \(Q(V)=\det V\) and denote its symmetric polarization
by \((V,W)_Q\), normalized by \((V,V)_Q=Q(V)\). We write
\[
  U=\operatorname{tr}B,\quad V=2B-U I,\quad
  S=2A-(\operatorname{tr}A)I,\quad Q(S)=d_A .
\]
For a fixed commutator all the values of \(V\) lie on \(V_0+\mathbb{Q} S\),
where \(V_0\) is any one of them. Indeed, the rational centralizer of a
nonscalar two-by-two matrix is spanned by that matrix and the identity, as one
sees in a basis \(v,Av\). Since \(U^2+Q(V)=4n\), we obtain the definite norm
equation
\begin{equation}
  (2(V,S)_Q)^2+d_A(2U)^2
  =4\{d_A(4n-Q(V_0))+(V_0,S)_Q^2\}.
  \tag{6}\label{eq:fiber}
\end{equation}
Simultaneous conjugation and~\eqref{eq:distance} show that the right side is a
nonnegative integer of size \(O(n^2)\). The two integers on the left determine
\(B\) in this fiber.

The equation \(X^2+dY^2=N\), with \(d>0\) integral, has
\(O_\epsilon(N^\epsilon)\) solutions for \(N>0\), uniformly in \(d\). Indeed,
after absorbing the square part of \(d\) into \(Y\) we divide both variables
by their greatest common divisor, whose square divides \(N\). For the
resulting squarefree \(d'\) and right side \(N'>1\), the second variable is a
unit modulo \(N'\). The ratio of the variables therefore gives a root of
\(a^2=-d'\bmod N'\). At odd prime powers there are at most two roots, by
lifting units. For a prime dividing \(d'\) there is no lift past the first
power. At powers of two there are at most four roots. For two odd roots, the
two factors in their difference of squares have minimum \(2\)-adic valuation
one unless one of the factors vanishes, and the even case is immediate. The
Chinese remainder theorem gives \(O(\tau(N'))\) choices.

Two vectors with the same ratio have determinant divisible by \(N'\) and of
absolute value at most \(N'/\sqrt{d'}\), as one sees by rescaling the ellipse
to a circle. They are parallel or, in the case of equality, perpendicular on
that circle. Thus each ratio accounts for at most four vectors. The cases
\(N'=1\) and \(N=0\) are immediate. Summing over the possible common divisors
gives the asserted bound. Applied to~\eqref{eq:fiber}, this
proves~\eqref{eq:count} even at an elliptic fixed point.
\end{proof}

For instance, if a matrix
\(\left(\begin{smallmatrix}a&b'\\c&d\end{smallmatrix}\right)\) fixes \(i\),
then \(d=a\) and \(b'=-c\), so that \(a^2+c^2=n\). At \(\rho=(1+i\sqrt3)/2\)
the corresponding conditions are \(a=c+d\) and \(b'=-c\), whence
\(c^2+cd+d^2=n\). The argument by commutators requires no lower bound for the
distance from either point.

\section{\texorpdfstring{T\kern0.04em wo}{Two} equal determinants}\label{sec:factor}

We turn to~\eqref{eq:square}. The \emph{content} of \(v\in\Lambda\) is the
greatest common divisor of its coordinates in the basis given by \(s_z^{-1}\).
The number \(N_\Lambda(R)\) of nonzero vectors of length at most \(R\)
satisfies
\begin{equation}
  N_\Lambda(R)\ll R^2+\sqrt{y} R,\qquad
  \min_{v\ne0}|v|\gg y^{-1/2}.
  \tag{7}\label{eq:vectors}
\end{equation}
Indeed, \((j,k)\) maps to \(((j-kx)/\sqrt{y},k\sqrt{y})\). Separating the
horizontal row and recalling that \(y\ge\sqrt{3}/2\) gives both assertions.

We consider positively oriented bases \(B\) of sublattices of \(\Lambda\).
Each sublattice has a distinguished basis \([v,w']\). Its first vector \(v\)
is the lexicographically least among the shortest nonzero vectors, and the
second is the completion satisfying
\(-1/2\le v\cdot w'/|v|^2<1/2\). A shortest vector is primitive in the
sublattice, and all oriented completions differ by multiples of it. We call
this the \emph{chosen basis}. It satisfies
\begin{equation}
  R=|v|\ll \sqrt{m},\qquad |w'|\ll m/R
  \quad\text{if its covolume is }m,
  \tag{8}\label{eq:reduction}
\end{equation}
since \(|w'|\ge R\) and the component perpendicular to \(v\) has length
\(m/R\).

The choice of basis can be recognized by a bounded number of polynomial sign
conditions of bounded degree in the entries. Indeed, the half-open projection
condition and \(|w'|\ge R\) imply that the perpendicular component has length
at least \(\sqrt{3} R/2\). Any combination \(jv+kw'\) of length at most \(R\)
then satisfies \(|k|\le1,\ |j|\le 2\). Minimality and the lexicographic
convention need only be tested on these finitely many nonzero combinations.
This includes lattices with symmetries.

For \(m=pq\in\mathcal{M}\) and a primitive matrix \(g\) of determinant
\(m^2\), meaning that its four entries have greatest common divisor one, the
lattice
\[
  L_g=s_z^{-1}\{v\in\mathbb{Z}^2:g v\in m\mathbb{Z}^2\}
\]
has index \(m\) in \(\Lambda\). This follows from rank one modulo each prime
dividing \(m\) and the Chinese remainder theorem. Let \(B\) be the chosen
basis of \(L_g\) and put \(A=(g_z/m)B\). Both matrices have columns in
\(\Lambda\) and determinant \(m\), and
\begin{equation}
  g_z=A\operatorname{adj} B .
  \tag{9}\label{eq:factor}
\end{equation}
Conversely every pair \(A,B\) of this determinant with columns in \(\Lambda\)
gives an integral \(g\) by~\eqref{eq:factor}, since \(g=(s_z
A)\operatorname{adj}(s_z B)\). If the resulting \(g\) is primitive, the
lattice spanned by \(B\) is contained in \(L_g\), so the two lattices agree by
index. With \(B\) chosen, the pair is unique.

In preparation for a second moment we define \(S_m\) for \emph{every} integer
\(P^2\le m\le4P^2\) as the sum of
\begin{equation}
  w(d(i,AB^{-1}i))\exp(\pm iT d(i,AB^{-1}i))
  \tag{10}\label{eq:summand}
\end{equation}
over pairs of determinant \(m\) with columns in \(\Lambda\) subject to the
following conditions.

The matrix \(B\) is the chosen basis of its integral span and its first column
has length at least \(P^{1-b}\). Both first columns have content one. In each
matrix the first column has length between \(c P^{1-b}\) and \(C P\), and the
second has length at most \(C P^{1+b}\).

These last length bounds follow on the support of~\eqref{eq:summand}
from~\eqref{eq:distance} and~\eqref{eq:reduction} for sufficiently small
absolute \(c\) and large \(C\). To compare this sum with the one
in~\eqref{eq:square} for \(m\in\mathcal{M}\) we first count the affected terms
without their weights.

If \(g\) has content \(h>1\), the greatest common divisor of its four entries,
then \(h\mid m\) and \(h\ge P\). Every index \(m\) sublattice contains
\(m\Lambda\) and corresponds in integral coordinates to one line modulo each
of \(p,q\). For a factorization of the given matrix, each line must lie in the
kernel of \(g\) modulo the corresponding prime. Thus there are at most
\(\prod_{\ell\mid h}(\ell+1)\ll h\) choices for the sublattice of \(B\), and
\(A\) is then determined. This multiplicity occurs, for example, when
\(g=mI\), in which case both lines are arbitrary. By \eqref{eq:count} applied
to \(g/h\), the total number of imprimitive products counted in the original
sum and in the sum over pairs is
\begin{equation}
  \ll_\epsilon P^\epsilon\sum_{h\mid m,\ h>1}
  h\{(m/h)^2+(1+y)m/h\}
  \ll_\epsilon P^{31/10+\epsilon}.
  \tag{11}\label{eq:imprimitive}
\end{equation}

Next we estimate the loss from a short first column of \(B\). For a dyadic
range \([R,2R)\) below \(P^{1-b}\), the number of possible sublattices is
\[
  \ll \sum_{h\mid m}h\, N_\Lambda(2R/h)
  \ll_\epsilon P^\epsilon (R^2+\sqrt{y} R).
\]
For a first column of content \(h\) the solutions of the determinant equation
for the second column differ by multiples of the primitive first direction.
Modulo the first column there are at most \(h\) choices. For each such \(B\)
the first column of \(A\) has length \(\asymp R\) on the support and the
second has length \(O(m/R)\). Hence the count for \(A\) is
\[
  \ll \sum_{h\mid m} N_\Lambda(C' R/h)(1+hm/R^2)
  \ll_\epsilon P^\epsilon m(1+\sqrt{y}/R)
\]
with an absolute \(C'\). The product is \(O_\epsilon(P^\epsilon
m(R+\sqrt{y})^2)\). By \eqref{eq:vectors} there are \(O(\log P)\) nonempty
dyadic ranges, so the loss is \(O_\epsilon(P^{4-2b+\epsilon})\).

Finally, under the length restrictions, a first column of content \(h\mid m\)
admits \(O(h P^{2b})\) second columns. By \eqref{eq:vectors} the sum over
first columns is \(O_\epsilon(P^{2+2b+\epsilon})\) per matrix. Its part with
\(h>1\) is \(O_\epsilon(P^{31/20+2b+\epsilon})\) since \(h\ge P\). The
condition on the content of the first columns thus removes
\(O_\epsilon(P^{71/20+4b+\epsilon})\) pairs.

We combine \eqref{eq:imprimitive} with the two estimates for the first
columns. Allowing \(O(P^{b/2})\) for the weight and summing over at most
\(4P^2\) values of \(m\) gives a total error of
\(O_\epsilon(P^{6-3b/2+\epsilon})\). It therefore suffices to prove
\begin{equation}
  \sum_{P^2\le m\le4P^2}|S_m|^2\ll_\epsilon P^{10-2b+\epsilon}.
  \tag{12}\label{eq:moment}
\end{equation}
Indeed, with~\eqref{eq:summand} defined before squaring, Cauchy--Schwarz gives
\[
  \sum_{m\in\mathcal{M}}|S_m|
  \le |\mathcal{M}|^{1/2}\left(\sum_{m\in\mathcal{M}}|S_m|^2\right)^{1/2}
  \le 2P\left(\sum_{P^2\le m\le4P^2}|S_m|^2\right)^{1/2}.
\]
The extension to all integers occurs only in the last inequality, where every
summand is nonnegative. In particular, the argument requires no uniqueness of
the factorization for nonsquarefree \(m\).

\section{The lattice of second columns}\label{sec:lattice}

Expanding~\eqref{eq:moment} gives four matrices \(M_j=[a_j,v_j]\),
\(1\le j\le4\), in the order \(A,B,A',B'\). The phase divided by
\(\pm T\) is \(r_{12}-r_{34}\), where \(r_{jk}=d(i,M_jM_k^{-1}i)\).
For fixed first columns the second columns lie in
\begin{equation}
  \mathcal{L}=\{(v_1,\ldots,v_4)\in\Lambda^4:
  \det(a_1,v_1)=\cdots=\det(a_4,v_4)\}.
  \tag{13}\label{eq:lattice}
\end{equation}
The common determinant varies. By \eqref{eq:vectors} there are \(O(P^8)\)
choices for the first columns, and for each choice there are \(O(P^{2+8b})\)
possible tuples of second columns. Indeed, for each integer \(m\) in the
range, primitivity implies that the solutions for \(v_j\) have spacing
\(|a_j|\).

The lattice~\eqref{eq:lattice} has rank five and covolume \(O(P^3)\) in its
real span. Let \(J\) be the linear map that subtracts the first determinant
from each of the other three. By primitivity \(J\) maps \(\Lambda^4\) onto
\(\mathbb{Z}^3\). A basis of the kernel lattice together with lifts of the
standard basis gives a basis of \(\Lambda^4\). The orthogonal projections
of the three lifts onto the complement of the kernel have volume
\(1/\sqrt{\det(JJ^{\mathsf T})}\). Since the ambient covolume is one,
\[
  \operatorname{covol}(\mathcal L)^2
  =\det(JJ^{\mathsf T})=\sum_j\prod_{k\ne j}|a_k|^2.
\]
Indeed, \(JJ^{\mathsf T}\) is the sum of
\(\operatorname{diag}(|a_2|^2,|a_3|^2,|a_4|^2)\) and
\(|a_1|^2\mathbf{1}\mathbf{1}^{\mathsf T}\), where
\(\mathbf{1}=(1,1,1)^{\mathsf T}\).

For all but \(O_\epsilon(P^{7.95+\epsilon})\) choices of the first columns,
the shortest nonzero vector of~\eqref{eq:lattice} has length at least
\(P^{0.59}\). Here and below decimal exponents denote exact rational numbers.
Indeed, if a nonzero vector \((u_j)\) is shorter, its common determinant \(q\)
cannot vanish, since vectors of \(\Lambda\) parallel to \(a_j\) are integral
multiples of \(a_j\). Moreover \(|q|\ll P^{1.59}\). For each such nonzero
integer the number of pairs \(a,u\) of lengths at most \(CP,P^{0.59}\),
respectively, with \(\det(a,u)=q\) is \(O_\epsilon(P^{1.59+\epsilon})\). To
see this, we write \(u=h u_0\) with \(u_0\) primitive and \(h\mid |q|\). For
\(|u_0|\asymp R\) the number of pairs is
\[
  \ll (R^2+\sqrt{y} R)(1+P/R)\ll P^{1.59},
\]
by~\eqref{eq:vectors}, since \(R\le P^{0.59}\) and \(\sqrt{y}\le P^{0.55}\).
The divisor and dyadic sums give the asserted estimate. Four copies of this
count and the summation over \(q\) give the exponent \(5\cdot1.59=7.95\). The
exceptional first columns thus contribute at most
\(O_\epsilon(P^{9.95+9b+\epsilon})\) to~\eqref{eq:moment} in absolute value.

For every remaining choice the covering radius of~\eqref{eq:lattice} in its
real span is \(O(P^{0.64})\). We recall the elementary argument. In dimension
\(d\) successive choices of a shortest lattice vector outside the span of
those already chosen give lengths \(l_1,\ldots,l_d\) in increasing order. In
an orthonormal frame adapted to these spans we divide coordinate \(j\) by
\(l_j\). A nonzero lattice vector whose last nonzero coordinate is \(j\) had
length at least \(l_j\), so its new length is at least one. Balls of radius
\(1/2\) pack in the rescaled lattice. Comparison of volumes modulo this
lattice gives \(\prod_j l_j\ll_d\operatorname{covol}(\mathcal{L})\). In our
case \(l_5\ll P^{3-4(0.59)}=P^{0.64}\). Rounding coefficients in the basis of
the real span formed by these five vectors proves the covering assertion.

The direction we wish to approximate is a shear of the first matrix alone. For
\(H=\lfloor P^{1/4}\rfloor\) we can choose a nonzero vector
\(\nu=(\nu_j)\in\mathcal{L}\), depending only on the four first columns, such
that
\begin{equation}
  H\nu=(a_1,0,0,0)+O(P^{0.89}).
  \tag{14}\label{eq:shift}
\end{equation}
Indeed, the vector \((a_1/H,0,0,0)\) lies in the real kernel and has length
\(\gg P^{3/4-b}\), so the covering estimate gives~\eqref{eq:shift}.

The shift necessarily changes \(m\). In fact its four determinants all equal a
nonzero integer \(q_\nu\). If they vanished, each \(\nu_j\) would be an
integral multiple of \(a_j\), contrary to~\eqref{eq:shift} and the lower bound
for the first-column lengths. The change in \(m\) is harmless precisely
because every common integer determinant in \([P^2,4P^2]\) occurs with
coefficient one in the expansion of~\eqref{eq:moment}.

We partition \(\mathcal{L}\) into cosets of \(\mathbb{Z}\nu\) and each coset
into consecutive blocks of \(H\) points. In every block meeting the support,
all the second columns have length \(O(P^{1+b})\) and the common determinant
belongs to \([P^2/2,5P^2]\) for large \(P\), since \eqref{eq:shift} changes
the determinant over a block by \(O(P^{1.89})\). The same spacing argument as
above therefore counts \(O(P^{2+8b})\) points in the union of these
\emph{full} blocks per choice of first columns. This accounts also for the
blocks that meet the support only in part.

More explicitly, the columns \(v_j(0)+n\nu_j\) in a block give determinant
\(m(0)+nq_\nu\). At every integer \(n\) the summand is the product of the two
weights at the resulting distances, the second weight conjugated, times the
exponential of the phase and the indicators for the conditions in
Section~\ref{sec:factor} and for the determinant range. No condition on the
prime factors of \(m(0)+nq_\nu\) remains.

\section{Variation of the distance along a lattice line}\label{sec:phase}

A block has the parametrization \(v_j(u)=v_j(0)+uH\nu_j,\ 0\le u\le1\), with
samples at \(u=n/H,\ 0\le n<H\). By linearity the length and determinant
bounds at the end of Section~\ref{sec:lattice} hold on the real interval. We
write \(\rho_j=|a_j|,\ s_j(u)=a_j\cdot v_j(u)/\rho_j^2\), and denote the
common determinant by \(m(u)\). Rotating the first column of each matrix to
the positive horizontal axis puts the matrix in the form
\[
  \begin{pmatrix}
    \rho_j&\rho_j s_j(u)\\0&m(u)/\rho_j
  \end{pmatrix}.
\]
The rotations on the left and right of the product preserve the norm
in~\eqref{eq:distance}. Consequently
\begin{equation}
  \begin{aligned}
    F_{ij}(u)&=\cosh r_{ij}(u)
    = C_{ij}+\frac{\rho_i^2\rho_j^2}{2m(u)^2}(s_i(u)-s_j(u))^2,\\
    C_{ij}&=\tfrac12(\rho_i^2/\rho_j^2+\rho_j^2/\rho_i^2).
  \end{aligned}
  \tag{15}\label{eq:cosh}
\end{equation}
In the ideal motion suggested by~\eqref{eq:shift} only \(v_1\) changes, by \(u
a_1\). The corresponding functions are
\begin{equation}
  \begin{gathered}
    F^*_{12}= C_{12}+D_0(u+E)^2,\quad
    D_0=\rho_1^2\rho_2^2/(2m(0)^2),\\
    E=s_1(0)-s_2(0),\quad
    F^*_{34}=F_{34}(0).
  \end{gathered}
  \tag{16}\label{eq:model}
\end{equation}
Here \(D_0\gg P^{-4b},\ D_0\ll1\).

The error in replacing \eqref{eq:cosh} by~\eqref{eq:model} need not be small
after multiplication by \(T\). We therefore compare derivatives before this
multiplication, retaining the original phase in the exponential. We take
derivatives through order 25. This order makes
\(T/H^{25}\asymp P^{-1/4-\xi}\), the scale used in Section~\ref{sec:weyl}.
With the \(C^{25}\) norm given by the maximum of the supremum norms of
the function and these derivatives, we have
\begin{equation}
  \|F_{ij}\|_{C^{25}}+\|F^*_{ij}\|_{C^{25}}\ll P^{4b},
  \qquad
  \|F_{ij}-F^*_{ij}\|_{C^{25}}\ll P^{-0.11+4b}.
  \tag{17}\label{eq:comparison}
\end{equation}
Indeed, the functions \(s_j\) have size \(O(P^{2b})\), and~\eqref{eq:shift}
bounds the differences between their slopes and the ideal slopes by
\(O(P^{-0.11+b})\). The function \(m(u)/P^2\) stays bounded away from zero and
differs from its initial value by \(O(P^{-0.11})\) in \(C^{25}\). Its inverse
square has the same property. Substitution in~\eqref{eq:cosh}
gives~\eqref{eq:comparison}.

On the part of the block where both distances lie in \([P^{-b},1]\), each of
\(F\) and \(F^*\) is at least \(1+c'P^{-2b}\) and at most 2 for large \(P\),
by~\eqref{eq:comparison}. For \(1\le j\le26\) the \(j\)-th derivative of
\(\operatorname{arcosh}\) on this range is \(O_j(P^{(2j-1)b})\), as follows by
differentiating \((X^2-1)^{-1/2}\). Hence the chain rule gives, with
\(\psi=r_{12}-r_{34}\),
\begin{equation}
  |\psi^{(25)}|\ll P^{300b},\qquad
  \left|\psi^{(25)}-
  (\operatorname{arcosh} F^*_{12})^{(25)}\right|
  \ll P^{-0.11+300b}.
  \tag{18}\label{eq:chain}
\end{equation}
Each term contains at most 25 factors formed from derivatives of \(F\). In a
difference, either \eqref{eq:comparison} applies to one of these factors or
the mean value theorem applies to the outer derivative, requiring derivatives
through order 26. The second ideal distance is constant.

To obtain a lower bound we write \(v=u+E,\ W(v)=(C_{12}+D_0 v^2)^2-1\). The
derivative of order \(j\ge1\) of the first ideal distance is
\(Q_j(v)/W(v)^{j-1/2}\), where
\begin{equation}
  Q_1=2D_0v,\qquad Q_{j+1}=W Q_j'-(j-\tfrac12)W'Q_j.
  \tag{19}\label{eq:recurrence}
\end{equation}
By induction \(Q_j\) has degree \(3j-2\) and leading coefficient
\(2(-1)^{j-1}(j-1)!D_0^{2j-1}\). In particular \(Q_{25}\) is a nonzero
polynomial of degree 73. We exclude intervals of radius \(P^{-1/10000}\) about
the real parts of the roots of \(Q_{25}(u+E)\). There are at most 73 such
intervals. Elsewhere, factorization over \(\mathbb{C}\) gives
\[
  |Q_{25}(u+E)|\gg P^{-196b-73/10000}.
\]
Since \(0<W\ll P^{8b}\) there, \eqref{eq:chain} yields, for sufficiently large
\(P\),
\begin{equation}
  P^{-0.01}\le|\psi^{(25)}(u)|\ll P^{300b}.
  \tag{20}\label{eq:derivative}
\end{equation}
The excluded intervals contain \(O(HP^{-1/10000}+1)\) sample points. This
calculation also covers \(C_{12}=1\). The only possible singularity in the
distance comparison occurs at a zero of \(W\), already excluded
by~\eqref{eq:comparison} and the cutoff.

All remaining restrictions on a block give unions of a bounded number of
intervals and isolated points. The length, determinant and chosen-basis
conditions are polynomial sign conditions of bounded degree. The distance
cutoffs have this form by~\eqref{eq:cosh}, whose denominator is positive. The
content conditions involve only the fixed first columns. By \eqref{eq:cosh}
each distance is monotone on a bounded number of pieces. Summation by parts on
these pieces therefore costs \(O(P^b)\) for the product of the two weights, by
their variation bounds. The interval decomposition concerns the full distance
range \([P^{-b},1]\). Any further vanishing of \(w\) within it is covered by
the variation estimate.

\section{Weyl differencing on a block}\label{sec:weyl}

In radians the phase is \(f(s)=\pm T\psi(s/H)\). On each interval retained
in~\eqref{eq:derivative}, differentiation in the sample coordinate \(s\) gives
\begin{equation}
  P^{-0.27}\le |f^{(25)}(s)|\le P^{-0.24}.
  \tag{21}\label{eq:sample}
\end{equation}
Indeed, by~\eqref{eq:parameters} we have \(T/H^{25}\asymp P^{-1/4-\xi}\). The
lower and upper bounds in~\eqref{eq:sample} enter the differencing argument
separately.

\begin{lemma}
For a real phase \(g\) on an interval of length at most \(H\) with
\(\lambda\le|g''|\le L,\ 0<\lambda<1\), the sum of \(\exp(ig(n))\) over the
integers in the interval is
\begin{equation}
  O((HL+1)\lambda^{-1/2}).
  \tag{22}\label{eq:second}
\end{equation}
\end{lemma}

\begin{proof}
We follow the Kusmin--Landau argument. Since \(g'\) is monotone, the set where
it lies within \(\sqrt\lambda\) of \(2\pi\mathbb{Z}\) consists of \(O(HL+1)\)
pieces, each of length at most \(2/\sqrt\lambda\). In each complementary
interval the increments \(g(n+1)-g(n)\) at adjacent integers are monotone and
lie in one gap between the excluded neighborhoods. The cotangent expression
for \((e^{iv}-1)^{-1}\) shows that its supremum and total variation there are
\(O(1/\sqrt\lambda)\). Telescoping the differences of successive exponentials
against these reciprocals, with one endpoint term, gives~\eqref{eq:second}.
\end{proof}

Let \(J=\lfloor P^{0.003}\rfloor\). For an arbitrary subinterval
of~\eqref{eq:sample} we form 23 successive forward differences of the phase,
with steps \(1\le h_i\le J\). On the common interval of definition of the
shifted terms, the second derivative of the resulting phase is a 23-fold
integral of \(f^{(25)}\) over the box of steps. The integrand has constant
sign on the original interval. Thus on every nonempty intersection the
absolute value of this second derivative is at least \(P^{-0.27}\) and at most
\(P^{-0.24}J^{23}\le P^{-0.171}\). Dividing \eqref{eq:second} by \(H\) bounds
the normalized sum by
\begin{equation}
  \ll (P^{-0.171}+H^{-1})P^{0.135}\ll P^{-0.036}.
  \tag{23}\label{eq:weyl}
\end{equation}

We extend the sequences by zero. For \(1\le J\le H\) and a
sum \(S=\sum z_n\) with \(|z_n|\le1\) supported on an interval of at most
\(H+1\) integers, we have
\begin{equation}
  |S/H|^2\ll J^{-1}+
  \max_{1\le h\le J}\left|H^{-1}\sum z_{n+h}\overline{z_n}\right|.
  \tag{24}\label{eq:difference}
\end{equation}
This follows on writing \(JS=\sum_n\sum_{j=1}^J z_{n+j}\), applying
Cauchy--Schwarz over at most \(H+J+1\) indices and expanding the square. Every
intersection in the iteration is an interval. Starting from~\eqref{eq:weyl},
successive applications of~\eqref{eq:difference} give a normalized bound
\(O(P^{-0.003/2^{23}})\) for the original sum, uniformly on subintervals.
Since \(0.003/2^{23}>10^{-10}\), inclusion of the discarded points and the
cost of the weights from Section~\ref{sec:phase} gives a bound per block of
\[
  \ll H P^{-10^{-10}+b}.
\]
The \(O(P^8)\) choices of first columns and the full block count of
Section~\ref{sec:lattice} now bound \eqref{eq:moment} by
\[
  \ll_\epsilon P^{9.95+9b+\epsilon}+P^{10+9b-10^{-10}},
\]
as desired. This proves~\eqref{eq:square}.

\section{A compactly supported radial kernel}\label{sec:kernel}

We now construct a kernel whose oscillatory terms have precisely the variation
allowed in~\eqref{eq:square}. We write \(d\mu=dx\,dy/y^2\) and
\(\Gamma=\mathrm{PSL}_2(\mathbb{Z})\), suppressing the central sign. For a
smooth compactly supported radial kernel \(f(r)\) on the plane of curvature
\(-1\), let
\[
  g_f(u)=\sqrt{2}\int_{|u|}^\infty
  \frac{f(r)\sinh r}{\sqrt{\cosh r-\cosh u}}\,dr .
\]
Convolution against \(f\) acts on a smooth eigenfunction of parameter \(t\) by
the scalar \(h_f(t)=\int_{\mathbb{R}}g_f(u)e^{itu}du\). Indeed, by the
polar-coordinate expression for the Laplacian, the circular mean about any
point satisfies \(M''+\coth(r)M'+(1/4+t^2)M=0\), with initial value the
eigenfunction at that point and initial derivative zero. Integration of the
equation in divergence form with factor \(\sinh r\) bounds the supremum of a
difference with zero initial value on \([0,r]\) by \(O_t(r^2)\) times itself.
This proves uniqueness at zero. We may therefore compute the scalar at \(i\)
with the eigenfunction \(y^{1/2+it}\). After the substitution \(y=e^u\) the
identity \(\cosh d(i,x+iy)=\cosh u+x^2/(2e^u)\) gives the formula.

Every smooth even compactly supported \(g\) arises by the inversion formula
\begin{equation}
  f(r)=-\frac1{\pi\sqrt{2}}\int_r^\infty
  \frac{g'(u)}{\sqrt{\cosh u-\cosh r}}\,du .
  \tag{25}\label{eq:inversion}
\end{equation}
In the variables \(\cosh u,\cosh r\) the inversion follows by interchanging
two integrals and applying \(\int_a^c ((c-v)(v-a))^{-1/2}dv=\pi\). The same
identity gives injectivity. Translating the lower endpoint to zero in the new
variable proves smoothness, since \(g(\operatorname{arcosh} v)\) is smooth up
to \(v=1\) by evenness. The transform preserves support radii.

Let \(p\) be a real even smooth function of integral one supported in
\((-1/4,1/4)\), and define \(f\) by \(g_f(u)=2p(u)\cos(Tu)\). Repeated
integration by parts gives \(h_f(T)=1+O_A(T^{-A})\) for every \(A>0\). The
kernel \(k\) of convolution twice by \(f\) is real, radial by invariance, and
supported in \(r\le1/2\). The identity \(g_k=g_f*g_f\) follows from
multiplication of the scalars for all real \(t\) and Fourier uniqueness.
Direct convolution yields
\[
  g_k(u)=2(p*p)(u)\cos(Tu)+E_T(u),\qquad
  \|E_T\|_{C^j}\ll_{j,A} T^{-A}
\]
for each fixed \(j,A\), by integration by parts in the mixed terms. The error
is even. We claim that
\begin{equation}
  \begin{aligned}
    |k(r)|&\ll \min(T,\sqrt{T/r})\quad (0\le r\le1),\\
    k(r)&=\sqrt{T}\sum_{\pm} w_\pm(r)e^{\pm iTr}+O(r^{-1})
    \quad(T^{-1}\le r\le1),\\
    |w_\pm(r)|&\ll r^{-1/2},\qquad |w_\pm'(r)|\ll r^{-3/2}.
  \end{aligned}
  \tag{26}\label{eq:kernel}
\end{equation}
At \(r=0\) the first entry of the minimum applies.

In \eqref{eq:inversion} the even error contributes \(O_A(T^{-A})\).
Differentiation of \(p*p\) contributes \(O(1)\) since its derivative is
\(O(u)\) on the support. For the remaining integrals we set \(s=u-r\) and
\[
  q_r(s)=(p*p)(r+s)
  \sqrt{\frac{s}{\cosh(r+s)-\cosh r}}.
\]
Then \(q_r(0)=(p*p)(r)/\sqrt{\sinh r}\) for \(r>0\), and
\(|q_r^{(j)}(s)|\ll(r+s)^{-1/2-j}\) for \(j=0,1\) on the support. Indeed, the
denominator divided by \(s\) is the average of \(\sinh\) over \([r,r+s]\).

Replacing \(q_r(s)\) by \(q_r(0)\) in the integrals against \(s^{-1/2}\exp(\pm
iTs)\) on \([0,\infty)\) introduces, before the factor \(T\), an error
\(O(1/(Tr))\) by one integration by parts. Indeed, the derivative of
\(s^{-1/2}(q_r(s)-q_r(0))\) has \(L^1\)-norm \(O(1/r)\) on splitting at
\(s=r\), and the boundary values vanish. By scaling, the remaining integral is
a constant times \(T^{-1/2}\), with convergence at infinity by parts. This
proves~\eqref{eq:kernel} for \(r\ge T^{-1}\), with \(w_\pm\) constant
multiples of \(q_r(0)\).

For \(r<T^{-1}\) the part up to \(u=2/T\) is \(O(T)\) since \(|g_k'(u)|\ll
T^2u\). Beyond \(2/T\) the inverse square root in~\eqref{eq:inversion} is
\(O(1/u)\) with derivative \(O(1/u^2)\), and one integration by parts in the
oscillatory term again gives \(O(T)\). In particular, restricting the weights
in~\eqref{eq:kernel} to \(r\ge P^{-b}\) gives the variation bound required
in~\eqref{eq:square}.

\section{Hecke amplification}\label{sec:amplification}

Let \(\mathcal{D}_n\) be the set of integral matrices of determinant \(n\)
modulo sign, and define
\[
  T_n F(z)=n^{-1/2}\sum_{g\in\Gamma\backslash\mathcal{D}_n} F(gz).
\]
The left cosets correspond to index \(n\) row sublattices of \(\mathbb{Z}^2\)
via oriented bases. Finiteness follows also from containment of
\(n\mathbb{Z}^2\). The products needed here are
\begin{equation}
  T_m T_n=T_{mn}\quad ((m,n)=1),\quad
  T_p^2=T_{p^2}+1,\quad T_{p^2}^2=T_{p^4}+T_{p^2}+1 .
  \tag{27}\label{eq:hecke}
\end{equation}
For the first formula, primary decomposition gives a unique chain of
sublattices of successive indices \(m,n\) over each final lattice. For the
product \(T_pT_{p^j}\) with \(j\ge1\), the intermediate lattices of index
\(p\) correspond to lines containing the reduction of the final lattice modulo
\(p\). There is one such line unless the final lattice is contained in
\(p\mathbb{Z}^2\), in which case there are \(p+1\). Dividing the latter
lattices by \(p\) and accounting for the normalization gives
\(T_{p^{j+1}}+T_{p^{j-1}}\). The remaining two identities in~\eqref{eq:hecke}
follow.

For a real radial kernel \(f\) as above, let \(F\) denote the operator on the
surface given by convolution of the lifted function. Its kernel
\(\sum_{\gamma\in\Gamma} f(d(z,\gamma w))\) is symmetric. The kernel of \(T_n
F\) is
\begin{equation}
  n^{-1/2}\sum_{g\in\mathcal{D}_n} f(d(z,gw)).
  \tag{28}\label{eq:kernel-sum}
\end{equation}
Indeed, expansion in cosets in the first variable gives this expression by
\(d(gz,w)=d(z,\operatorname{adj}(g)w)\) and the adjugate bijection. The sums
are locally finite and have compact support in the other variable for each
fixed point on the quotient, by finiteness of the coset space and compactness
of the ball. Symmetry of~\eqref{eq:kernel-sum} and invariance of the plane
convolution under isometries imply self-adjointness of \(T_n F\) on test
functions and commutation of \(F,T_n\).

In particular the eigenvalues \(\lambda_\phi(n)\) of the normalized Hecke
operators are real. This follows directly from~\eqref{eq:kernel-sum} with a
real radial approximate identity in place of \(f\). Alternatively, we may
apply \eqref{eq:kernel-sum} to \(\phi\) with \(h_f(T)\ne0\). For the latter
argument, absolute integrability of the pairing follows from Cauchy--Schwarz
applied with the kernel \eqref{eq:kernel-sum} formed from \(|f|\). Its row and
column integrals are constant and finite by unfolding.

There are \(\gg P/\log P\) primes in \([P,2P]\). For an elementary proof, let
\(\theta(X)=\sum_{p\le X}\log p\). The upper bound on the central binomial
coefficient gives \(\theta(X)-\theta(X/2)\le X\log 2+O(\log(2X))\) after
rounding to integers, whence \(\theta(X)\le2X\log 2+O(\log^2(2X))\). For
\(N=\lfloor P\rfloor\) we have \(\log \binom{2N}{N}\ge 2N\log 2-O(\log N)\).
Primes up to \(\sqrt{2N}\) contribute \(O(\sqrt{N}\log N)\) since each prime
power contributes at most one to the valuation sum. Larger primes have
exponent at most one, with no contribution for \(2N/3<p\le N\). Subtraction of
\(\theta(2N/3)\) proves the assertion.

If at least half of these primes satisfy \(|\lambda_\phi(p)|\ge1/2\), we
denote this subset by \(\mathcal{P}\) and set \(e=1\). Otherwise we choose the
complementary subset and set \(e=2\), since
\(\lambda_\phi(p^2)=\lambda_\phi(p)^2-1\). In either case
\[
  \mathcal{A}=\sum_{p\in\mathcal{P}}\eta_p T_{p^e},\qquad
  \eta_p=\operatorname{sgn}\lambda_\phi(p^e),\qquad
  |\lambda_\phi(\mathcal{A})|\gg P/\log P.
\]
We apply Cauchy--Schwarz in \(L^2\) to the pairing of the kernel row of
\(\mathcal{A}F\) at \(z\) with \(\phi\). By real symmetry and commutation the
squared norm of the row is the diagonal kernel of \(\mathcal{A}^2 F^2\).
Equations~\eqref{eq:hecke} and~\eqref{eq:kernel-sum} thus give
\begin{equation}
  \begin{gathered}
    |h_f(T)\lambda_\phi(\mathcal{A})\phi(z)|^2
    \le
    \sum_{p\ne q\in\mathcal{P}}\eta_p\eta_q K_{(pq)^e}
    +\sum_{p\in\mathcal{P}}\sum_{j=0}^{e} K_{p^{2j}},\\
    K_n=\frac1{\sqrt{n}}\sum_{g\in\mathcal{D}_n} k(r(g)).
  \end{gathered}
  \tag{29}\label{eq:amplification}
\end{equation}
The first sum runs over ordered pairs of distinct primes. This direct argument
with the kernel row avoids any truncation of the continuous spectrum.

\section{The geometric sum at bounded and moderate heights}\label{sec:bulk}

We first allow arbitrary \(y\ge\sqrt{3}/2\) in the fundamental region. For
\(1\le D=\sqrt{n}\le4P^2\) and \(T^{-1}\le R\le1\), the
bounds~\eqref{eq:count} and~\eqref{eq:kernel} give
\begin{equation}
  \frac1D\sum_{\substack{g\in\mathcal{D}_n\\ r(g)\le R}} |k(r(g))|
  \ll_\epsilon P^\epsilon
  \left\{\frac TD+\sqrt{T}\big(D^{9/10}+(D+y)R^{1/2}\big)\right\}.
  \tag{30}\label{eq:shells}
\end{equation}
We decompose the ball into dyadic shells of upper radius \(u\), ending with a
ball at scale \(T^{-1}\). For \(u\le c_0 D^{-9/5}\) the second estimate
in~\eqref{eq:count} gives a constant term of cost at most \(T/D\), a term of
size \(O(\sqrt{T} D^3 u^{3/2})\ll\sqrt{T} D^{3/10}\) and a translation term
\(O(\sqrt{T} y u^{1/2})\). For all large \(P\) the final ball falls in this
range. On the remaining shells the first estimate in~\eqref{eq:count} gives
\(O_\epsilon(P^\epsilon\sqrt{T}(u^{-1/2}+(D+y)u^{1/2}))\), with \(u^{-1/2}\ll
D^{9/10}\). Logarithmic factors are absorbed.

Suppose now that \(y\le P^{11/10}\). Division in~\eqref{eq:amplification} by
the squared amplification costs at most \(O(P^{-2}\log^2 P)\). We suppress
factors of \(P^\epsilon\) in the next estimates.

The contribution of the equal-prime terms is \(\ll P^{-1}(T+\sqrt{T}(P^2+y))\)
by~\eqref{eq:shells} at \(R=1\). For \(e=1\) the distinct-prime terms have
\(D\asymp P\), so their contribution is \(\ll T/P+\sqrt{T}(P+y)\)
by~\eqref{eq:shells}.

For \(e=2\) the distinct primes give \(D=m=pq\asymp P^2\). Up to distance
\(P^{-b}\) their contribution is \(\ll
T/P^2+\sqrt{T}(P^{9/5}+(P^2+y)P^{-b/2})\) by~\eqref{eq:shells}. Beyond this
distance the error in~\eqref{eq:kernel} contributes \(\ll P^{2+b}\)
by~\eqref{eq:count} at \(u=1\) and the factor \(1/m\). For the main terms
\eqref{eq:square} applies with the weights restricted to \(r>P^{-b}\). There
are two orders of \(p,q\), and passage from matrices of both signs to
\(\mathcal{D}_n\) divides the sum by two. The resulting bound is
\[
  \ll_\epsilon P^{-2} P^{-2}\sqrt{T} P^{6-b+\epsilon}.
\]
The first two powers come respectively from amplification and the Hecke
factor \(1/m\). Thus the sum beyond the cutoff costs
\(O_\epsilon(\sqrt T\,P^{2-b+\epsilon})\). The shorter distances limit
the saving to \(b/2\), giving throughout this range
\begin{equation}
  |\phi(z)|^2
  \ll_\epsilon P^\epsilon\big(T/P+\sqrt{T}\,P^{2-b/2}\big).
  \tag{31}\label{eq:bulk}
\end{equation}
Estimating at radius one in absolute value would give \(\sqrt{T} P^2\) for the
last main term. This is the only term for which we need the cancellation of
Sections~\ref{sec:factor}--\ref{sec:weyl}.

\section{Fourier expansion in the cusp}\label{sec:fourier}

We first collect the Fourier estimates used at large height. In the
intervening range we return to the geometric sum along translation orbits.

On a strip of one period with \(y\ge Y\), the integral
of \(|\phi|^2\,d\mu\) is \(O(1+1/Y)\). Indeed, for a point \(x_0+iy_0\) in the
fundamental region its images in the strip modulo translations are counted by
primitive bottom rows up to sign satisfying
\[
  |c|\le1/\sqrt{y_0Y},\qquad |cx_0+d|\le\sqrt{y_0/Y}.
\]
Counting \(c=0\) separately gives the assertion. The same multiplicity applies
to hyperbolic energy. For \(Y=\sqrt{3}/2\), the entry \(c\) up to sign is zero
or one, and for \(c=1\) there are at most two choices of \(d\) by
\(|x_0+d|^2\le y_0/Y-y_0^2\). Thus the multiplicity is at most three almost
everywhere.

The total hyperbolic energy is \(\lambda_\phi\) by integration by parts. To
justify this identity we insert smooth height cutoffs tending to one whose
gradients tend uniformly to zero in hyperbolic norm. Cauchy--Schwarz in the
cross term first bounds the truncated gradient norm. Finiteness of the energy
then permits passage to the limit. Since the constant term vanishes, the
one-period Fourier inequality gives
\[
  1\le\int_{y\ge\sqrt{3}/2,\ |x|\le1/2}|\phi|^2\,d\mu
  \le \frac{4}{3}\frac{3\lambda_\phi}{4\pi^2}.
\]
In particular we may always choose \(t_\phi\) real and positive.

Our normalization of the Fourier expansion is
\begin{equation}
  \begin{aligned}
    \phi(x+iy)&=\sqrt{y}\sum_{n\ne0} c_n B_T(2\pi |n|y)e^{2\pi i n x},\\
    B_T(u)&=\frac{e^{\pi T/2}}2\int_{\mathbb{R}}
    \exp(-u\cosh v+iTv)\,dv.
  \end{aligned}
  \tag{32}\label{eq:fourier}
\end{equation}
Separation of variables gives \(u^2 B''+uB'-(u^2-T^2)B=0\). Differentiation
and integration by parts show that the integral solves this equation. For
fixed \(T\) it is asymptotic at infinity to \(e^{\pi
T/2}\sqrt{\pi/(2u)}e^{-u}\), by scaling \(v\) by \(1/\sqrt{u}\) and applying
dominated convergence. Near infinity reduction of order gives the second
solution as \(B_T(u)\int^u dv/(v B_T(v)^2)\). Its exponential growth precludes
square integrability. This proves~\eqref{eq:fourier}, with the scale absorbed
in \(c_n\).

For large \(T\) we shall need the estimates
\begin{equation}
  \begin{aligned}
    |B_T(u)|&\ll T^{-1/4}(|T-u|+T^{1/3})^{-1/4}
    &&(0<u\le 2T),\\
    |B_T(u)|&\ll e^{-c_1 u} &&(u>2T),\\
    \int_a^{2a}|B_T(Ts)|^2\frac{ds}{s}&\gg T^{-1}
    &&(1/16\le a\le 1/8).
  \end{aligned}
  \tag{33}\label{eq:bessel}
\end{equation}
Here \(c_1>0\) is absolute. A contour shift to \(\operatorname{Im}v=\pi/4\)
gives the second estimate, since the resulting absolute bound is a constant
times \(u^{-1/2}\exp(\pi T/4-u/\sqrt{2})\). Shifting to imaginary part
\(\pi/2\) gives
\begin{equation}
  B_T(u)=\tfrac12\int_{\mathbb{R}}
  \exp(i(Tv-u\sinh v))\,dv
  \tag{34}\label{eq:oscillatory}
\end{equation}
as an improper integral. The vertical sides at real parts \(\pm L\) tend to
zero since
\[
  \int_0^{\pi/2}e^{-u\cosh L\cos\theta}\,d\theta \ll (u\cosh L)^{-1}.
\]

On \(v\ge0\) the phase derivative \(T-u\cosh v\) decreases. Where its absolute
value exceeds \(h>0\), integration by parts on at most two intervals bounds
the integral by \(O(1/h)\). When \(|u-T|\le 4T^{1/3}\), we set \(h=T^{1/3}\).
The complementary part has length \(O(T^{-1/3})\) by \(\cosh v\ge1+v^2/2\).
For \(u>T+4T^{1/3}\) the derivative is bounded away from zero by \(u-T\). When
\(d=T-u>4T^{1/3}\), we set \(h=(Td)^{1/4}\le d/2\). Where the first derivative
has size at most \(h\) we have \(u\sinh v=\sqrt{(u\cosh
v)^2-u^2}\gg\sqrt{Td}\), so this part has length \(O(h/\sqrt{Td})\). The
negative half-line gives the conjugate. This proves the first estimate
in~\eqref{eq:bessel}.

For the lower bound let \(s=u/T\in[1/16,1/4]\),
\(v_s=\operatorname{arcosh}(1/s)\) and \(\Theta(s)=v_s-s\sinh v_s\). The two
stationary points in~\eqref{eq:oscillatory} give the uniform expansion
\begin{equation}
  B_T(Ts)=
  \sqrt{2\pi/T}\,(1-s^2)^{-1/4}
  \cos(T\Theta(s)-\pi/4)+O(T^{-1}).
  \tag{35}\label{eq:asymptotic}
\end{equation}
We localize by smooth cutoffs to fixed small neighborhoods of \(\pm v_s\). On
their complement the first derivative test with the cutoff on each half-line
gives \(O(T^{-1})\). Near \(v_s\) the appropriate coordinate is
\(w=\operatorname{sgn}(v-v_s) \sqrt{2(\Theta(s)-v+s\sinh v)}\). Taylor's
formula with integral remainder gives a smooth coordinate with uniformly
bounded inverse derivatives on a sufficiently small neighborhood, since the
negative of the second derivative is bounded below there. The Jacobian at zero
is \((1-s^2)^{-1/4}\).

We subtract this value times a fixed cutoff equal to one near zero from the
transformed amplitude. The remainder is \(w\) times a smooth bounded function
of bounded variation. Thus its integral is \(O(T^{-1})\) by parts against
\(\exp(-iTw^2/2)\). Removing the cutoff in the constant term costs
\(O(T^{-1})\) by parts. The Gaussian integral is \(\sqrt{2\pi/T}e^{-i\pi/4}\),
as follows by inserting a positive real damping and letting it decrease to
zero, with the tails controlled by parts. The other stationary point gives the
conjugate, proving \eqref{eq:asymptotic}.

Finally \(\Theta'(s)=-\sinh v_s\) is bounded away from zero. On integrating
the squared cosine in~\eqref{eq:asymptotic} against the smooth positive factor
on \([a,2a]\), the term of double frequency is \(O(T^{-1})\) by parts, before
the outside factor \(T^{-1}\). The constant term gives the uniform lower
bound.

A first consequence of~\eqref{eq:fourier}--\eqref{eq:bessel} and the strip
multiplicity is
\begin{equation}
  \sum_{N\le |n|<2N}|c_n|^2\ll T+N\qquad(N\ge1).
  \tag{36}\label{eq:strip}
\end{equation}
Indeed, for \(Y=T/(32\pi N)\) we integrate from \(Y\) to \(2Y\) and apply
Fourier orthogonality. By \eqref{eq:bessel} the integral for each coefficient
is at least a constant times \(T^{-1}\). Summation over dyadic intervals also
bounds the sum for \(1\le |n|\le N\) by \(O((T+N)\log(2N))\).
When \(N\) is small, the term \(T\) in~\eqref{eq:strip}
precludes a bound of order \(NT^\epsilon\) from this argument alone.
We obtain the savings needed here by Hecke and Poincar\'e-series
amplification, independently of bounds for adjoint \(L\)-values.

\section{Cancellation along translation orbits}\label{sec:orbits}

At intermediate heights the geometric estimate can still be extended. The
horizontal distance between consecutive translates in the hyperbolic metric is
now small enough to give a long sum in each orbit. We put
\[
  \alpha_0=10^{-8},\qquad \beta_0=10^{-6}.
\]
Suppose that \(P^{11/10}\le y\le P^{2+\alpha_0}\) and \(D=\sqrt{n}\le4P^2\).
Up to radius \(P^{-\beta_0}\) we have~\eqref{eq:shells}. On the rest of the
support of~\eqref{eq:kernel} we group matrices modulo left multiplication by
integral translations. There are at most \(\sum_{d\mid n}d\ll_\epsilon
D^{2+\epsilon}\) left \(\Gamma\)-cosets. For the finer decomposition into
translation orbits, the number of orbits meeting the support is
\begin{equation}
  \ll_\epsilon P^\epsilon (D^2/y+D).
  \tag{37}\label{eq:orbits}
\end{equation}
Indeed, each such orbit contains \(\gg y\) matrices of distance bounded by a
fixed absolute constant. This follows by translating the real part of an image
\(x'+iy'\) with \(y'\asymp y,\ |x'-x|\ll y\). The row argument proving the
first estimate of~\eqref{eq:count} at \(u=1\) applies to any fixed larger
radius with a change of constant. Dividing that estimate by \(y\)
gives~\eqref{eq:orbits}.

On a fixed orbit the distance of the translate by \(l\in\mathbb{Z}\) is given
by
\[
  \begin{gathered}
    \cosh r_l=C_*+D_*(l/y+E_*)^2,\\
    C_*=\tfrac12(y/y'+y'/y),\quad D_*=y/(2y'),\quad E_*=(x'-x)/y .
  \end{gathered}
\]
With the starting image on the support, \(D_*\asymp1\). There are \(O(y)\)
terms with \(|l|\ll y\). Let \(a=\log y/\log P\),
\(k_0=\lfloor6/a+3/2\rfloor\). Then \(4\le k_0\le6\) and \(1/2\le
d_0=k_0-6/a\le3/2\). We apply \eqref{eq:recurrence} in the variable \(l/y\) at
order \(k_0\) and exclude intervals of radius \(P^{-1/10000}\) about the real
parts of the roots as in Section~\ref{sec:phase}. This removes
\(O(yP^{-1/10000}+1)\) terms. On the remaining bounded number of intervals
with \(P^{-\beta_0}\le r_l\le1\), we have
\begin{equation}
  P^{-0.01}y^{-d_0}\le
  \left|\left(\frac{d}{dl}\right)^{k_0} T r_l\right|
  \le P^{0.01}y^{-d_0}.
  \tag{38}\label{eq:orbit-derivative}
\end{equation}
Indeed the leading coefficient in~\eqref{eq:recurrence} is bounded away from
zero, the degree is at most 16, and \(W=\sinh^2 r_l\) lies between
\(P^{-2\beta_0}\) and a constant. This gives~\eqref{eq:orbit-derivative} in
view of~\eqref{eq:parameters}.

After \(k_0-2\) differences with \(J=\lfloor P^{0.003}\rfloor\), the
parameters in~\eqref{eq:second} may be chosen as \(\lambda=P^{-0.01}y^{-d_0},\
L=P^{0.022}y^{-d_0}\). The bound divided by \(y\) is
\[
  \ll P^{0.027}y^{-d_0/2}+P^{0.005}y^{-1+d_0/2}
  \ll P^{-0.2}.
\]
At most four applications of~\eqref{eq:difference}, with interval size
\(O(y)\), and inclusion of the removed terms give the unweighted bound
\(O(yP^{-1/10000})\) on every subinterval. By \eqref{eq:kernel} and piecewise
monotonicity the weight variation costs \(O(P^{\beta_0/2})\). In view
of~\eqref{eq:orbits}, the normalization by \(D\) and the error term
of~\eqref{eq:kernel}, the part of \(K_n\) beyond the cutoff is therefore
\begin{equation}
  \ll_\epsilon P^\epsilon (D+y)
  \big(\sqrt{T}\,P^{-1/10000+\beta_0/2}+P^{\beta_0}\big).
  \tag{39}\label{eq:orbit-bound}
\end{equation}
Combining~\eqref{eq:shells} and~\eqref{eq:orbit-bound}
in~\eqref{eq:amplification} proves~\eqref{eq:bulk} throughout this range as
well. Indeed \(D+y\ll P^{2+\alpha_0}\), \(\beta_0/2-\alpha_0>b/2\) and
\(1/10000-\beta_0/2-\alpha_0>b/2\). For distinct primes we have \(D\ge P\),
and the equal-prime terms, for which \(D=1\) is possible, still carry the
extra factor \(P^{-1}\) up to logarithms.

\section{\texorpdfstring{T\kern0.04em wo}{Two} estimates for Fourier coefficients}\label{sec:coefficients}

Beyond the range of translation orbits we return to~\eqref{eq:fourier}. The
Euclidean algorithm gives the row representatives
\(\left(\begin{smallmatrix}d_1&j\\0&d_2\end{smallmatrix}\right)\) with
\(d_1d_2=n,\ d_1,d_2>0,\ 0\le j<d_2\). Inserting \eqref{eq:fourier} in \(T_n\)
and summing over \(j\) yields
\begin{equation}
  \lambda_\phi(n)c_l=\sum_{d\mid(n,|l|)}c_{nl/d^2}.
  \tag{40}\label{eq:coefficients}
\end{equation}
We first deduce that for \(1\le N\le T^{3/4}\),
\begin{equation}
  \sum_{1\le |l|\le N}|c_l|^2
  \ll_\epsilon T^\epsilon (TN)^{1/2}.
  \tag{41}\label{eq:mean}
\end{equation}
Let the primes \(p\) range between \(X=\sqrt{T/N}\) and \(2X\). For each prime
\eqref{eq:hecke} gives a choice of \(e(p)\in\{1,2\}\) with
\(|\lambda_\phi(p^{e(p)})|\ge1/2\). For a fixed \(l\) we omit its prime
divisors, losing at most \(\log_2(2N)\) primes out of \(\gg X/\log X\). By
\eqref{eq:coefficients} each remaining pair contributes at least \(|c_l|^2/4\)
to \(|c_{lp^{e(p)}}|^2\). The resulting indices have absolute value at most
\(4T\) and at most \(\tau(|lp^{e(p)}|)\) preimages. Thus~\eqref{eq:strip},
summed over dyadic intervals and combined with the divisor bound,
proves~\eqref{eq:mean}.

For \(|2\pi y-T|\le T^{1/3}\), \eqref{eq:bessel} gives
\(y|B_T(2\pi y)|^2\ll T^{1/3}\). At \(N=1\),
\eqref{eq:mean} gives only \(|c_{\pm1}|^2\ll_\epsilon T^{1/2+\epsilon}\).
Thus one mode can cost \(T^{5/6+\epsilon}\) in the squared bound.
To save a power at the turning point we prove
\begin{equation}
  |c_l|^2\ll_\epsilon T^{1/2-\mu+\epsilon}
  \qquad(1\le |l|\le T^\mu),\qquad \mu=10^{-5}.
  \tag{42}\label{eq:short}
\end{equation}
Its proof occupies the rest of this section and Section~\ref{sec:stationary}.
The reflection \(z\mapsto-\bar z\) commutes with \(T_n\) since conjugation
preserves the integral cosets. It therefore suffices to treat \(l>0\).

Let \(\chi\) be a nonzero nonnegative smooth function supported in a
sufficiently small interval about \(s_0=1/8\) inside \((1/16,1/4)\).
Compactness will determine the width of its support below. For each positive
integer \(m\) we set \(A=2\pi m/T\) and form the Poincar\'e series
\begin{equation}
  \begin{aligned}
    U_m(x+iy)&=A^{-1/2}\chi(Ay)
    \exp(iT(Ax+\Theta(Ay))),\\
    \mathcal{U}_m(z)&=\sum_{\gamma\in\Gamma_\infty\backslash\Gamma}
    U_m(\gamma z),
  \end{aligned}
  \tag{43}\label{eq:seed}
\end{equation}
where \(\Theta\) is as in~\eqref{eq:asymptotic} and \(\Gamma_\infty\) is the
integral translation group. Each seed is periodic and compactly supported on
the strip. Thus the series is locally finite and compactly supported on the
quotient. With the inner product linear in the first variable, unfolding
\eqref{eq:seed} gives
\begin{equation}
  \begin{gathered}
    \langle\phi,\mathcal{U}_m\rangle
    =c_m\, I_T,\\
    I_T=\int_0^\infty B_T(Ts)\chi(s)e^{-iT\Theta(s)}
    \frac{ds}{s^{3/2}},\qquad |I_T|\gg T^{-1/2}.
  \end{gathered}
  \tag{44}\label{eq:unfolding}
\end{equation}
Indeed, after multiplication by the conjugate phase the constant term
from~\eqref{eq:asymptotic} has nonzero integral against the cutoff, and the
opposite phase saves \(1/T\) by parts. The substitution \(s=Ay\) cancels all
powers of \(A\).

For \(X=T^{1/2+\mu}\), the argument of Section~\ref{sec:amplification} gives a
set of \(\gg X/\log X\) primes \(p\in[X,2X]\) with a common \(e\in\{1,2\}\)
and signs \(\eta_p\) such that \(\eta_p\lambda_\phi(p^e)\ge1/2\). All these
primes exceed \(l\). With \(m_p=lp^e\), equations~\eqref{eq:coefficients},
\eqref{eq:unfolding} and Cauchy--Schwarz imply
\begin{equation}
  |c_l|^2\ll T (\log X)^2 X^{-2}
  \left\|\sum_p\eta_p\mathcal{U}_{m_p}\right\|_2^2 .
  \tag{45}\label{eq:amplifier}
\end{equation}

In the inner product of two series we unfold the first to the strip. The term
with zero lower left entry gives \(\mathbf{1}_{m=m'}\int\chi(s)^2ds/s^2\). For
a positive lower left entry \(c\) the sum runs over \(d\bmod c\) coprime to
\(c\). We choose \(a_d d\equiv1\bmod c\), allowing the unique class when
\(c=1\). Summation over all translates \(d+jc\) opens the horizontal integral
to the whole line. More precisely, the image of \(z\) is
\(a_d/c-1/(c^2(z+d/c+j))\) modulo translations. With the new real variable
\(x=\operatorname{Re}z+d/c+j\) and with \(A=2\pi m/T,\ B=2\pi m'/T\) we obtain
the factor
\begin{equation}
  \exp(-2\pi i (m d +m'a_d)/c)
  \tag{46}\label{eq:residue}
\end{equation}
times a common integral. In the coordinates \(h=c/\sqrt{AB}\), \(s=Ay,\ v=h A
x\), \(R=v^2+h^2 s^2,\ t=s/R\), the quantity \(t\) is \(B\) times the
transformed height. The common integral is
\begin{equation}
  \begin{aligned}
    \mathcal{I}(h)&=h^{-1}(AB)^{-1/2}
    \iint \chi(s)\chi(t)e^{i(T/h)G_h(s,v)}
    \frac{ds\,dv}{s^2},\\
    G_h&=v+v/R+h(\Theta(s)-\Theta(t)).
  \end{aligned}
  \tag{47}\label{eq:integral}
\end{equation}
Here the prefactor is \(1/c\), since \(dx\,dy/y^2=ds\,dv/(h s^2)\). All sums
after unfolding are finite on the seed supports. In particular
\(R=s/t\asymp1\) forces \(h\ll1\). For \(e=1\) we have \(A,B\ll
T^{-1/2+2\mu}\) and there are no such terms. The diagonal alone then
gives~\eqref{eq:short} upon substitution in~\eqref{eq:amplifier}.

\section{Oscillation in the norm of the Poincar\'e series}\label{sec:stationary}

It remains to consider \(e=2\). In the two-variable integral
\eqref{eq:integral}, stationary phase in one variable leaves a critical value
independent of the other. More precisely, there is a fixed small \(h_0>0\)
such that for \(0<h\le h_0\),
\begin{equation}
  \begin{aligned}
    \mathcal{I}(h)&=\frac1c\left[
    (h/T)^{1/2}\sum_{\pm} b_\pm(h)e^{\pm iT F(1/h)}
    +O(h/T)\right],\\
    F(w)&=2\sqrt{1+w^2}-2\operatorname{arsinh}(1/w),
  \end{aligned}
  \tag{48}\label{eq:stationary}
\end{equation}
where the functions \(b_\pm\) are smooth with bounded derivatives up to
\(h=0\). For \(h_0\le h\ll1\) the integral is \(O(1/(cT))\) provided the
support of \(\chi\) is sufficiently narrow.

Initially let \(s,t\) belong to a fixed neighborhood of \(1/8\) so small that
\(R\) is close to one. For small \(h\) the variable \(v\) is then close to
\(1\) or \(-1\). The phase at \(h=0\) is \(v+1/v\), with nondegenerate
stationary points there. We fix neighborhoods in \(v\) on which the second
derivative stays bounded away from zero uniformly in these \(s,h\). After
narrowing the original neighborhood and choosing \(h_0\) small, the support
lies in these neighborhoods. The two stationary points in \(v\) are
\[
  v_\pm=h\sqrt{1-s^2}\ \pm\sqrt{1+h^2}.
\]
Indeed, at these values, writing \(L=\sqrt{1-s^2}\), we find \(R=1+2h v
L+2h^2s^2=1+2h^2\pm 2h\sqrt{1+h^2}L\) and \(R\sqrt{1-t^2}=L+2h v\), the latter
by squaring and positivity for small \(h\). It follows that
\[
  R^2\partial_v G_h=R^2+R-2v^2-2h v R\sqrt{1-t^2}=0 .
\]
Moreover \(\Theta(s)=\operatorname{arcosh}(1/s)-L\). At a stationary point we
have
\[
  \begin{aligned}
    (v+v/R)/h-L+\sqrt{1-t^2}&=2(v/h-L),\\
    \operatorname{arcosh}(1/t)-\operatorname{arcosh}(1/s)
    &=\log\frac{R+L+2hv}{1+L}\\
    &=2\log(\sqrt{1+h^2}\pm h).
  \end{aligned}
\]
Thus \(G_h/h=\pm F(1/h)\) on the two respective branches.
As the critical value is independent of \(s\), differentiation along
either branch gives \(\partial_s G_h=0\) there as well. We therefore
apply stationary phase in \(v\), transverse to the two critical curves.
Along these curves \(\partial_v^2G_h\to\pm2\) as \(h\to0\).

The quadratic change of variable and remainder estimate in the proof
of~\eqref{eq:asymptotic} now apply in \(v\) with frequency \(T/h\). The
leading coefficient is obtained by evaluating the amplitude at \(v_\pm\),
dividing by \(|\partial_v^2 G_h|^{1/2}\) and integrating in \(s\), with a
constant factor from the Gaussian integral. This coefficient is smooth in
\(h\) on the closed small interval since \(R\) stays away from zero and the
stationary points in \(v\) remain nondegenerate. This proves~\eqref{eq:stationary}.

For \(h\ge h_0\) the possible triples \(h,s,v\) lie in a fixed compact set. At
\(s=t=s_0\), hence \(R=1\), the two partial derivatives are
\[
  \partial_v G_h=2h(hs^2-v L),\qquad
  \partial_s G_h=-2h^2s(v+hL).
\]
They cannot vanish together. By compactness there is a fixed sufficiently
narrow support of \(\chi\) on which the gradient is bounded away from zero for
these \(h\). One integration by parts with the vector field \(\nabla
G_h/|\nabla G_h|^2\) gives the stated error. Shrinking the support preserves
the small-\(h\) analysis and~\eqref{eq:unfolding}.

For \(m=lp^2,\ m'=lq^2\) we have
\[
  w=1/h=\frac{2\pi l p q}{cT},\qquad
  1\le c\ll T^{3\mu}.
\]
For fixed \(c,d\) and either sign in~\eqref{eq:stationary}, the factor
\eqref{eq:residue} is a product of a function of \(p\) and a function of
\(q\). We shall prove a bilinear estimate with arbitrary complex coefficients
\(|u_p|,|v_q|\le1\), indexed by all integers in \([X,2X]\). This includes the
prime sums upon setting the other coefficients equal to zero. With
\(b_*(h)=h^{1/2}b_\pm(h)\mathbf{1}_{h\le h_0}\) we claim that
\begin{equation}
  \left|\sum_{p,q} u_p v_q b_*(h)\exp(\pm iT F(w))\right|
  \ll X^2 T^{-0.01}.
  \tag{49}\label{eq:bilinear}
\end{equation}
Cauchy--Schwarz in \(p\) costs \(O(X)\) in the squared bound, which we expand
in \(q,q'\). Pairs with \(|q-q'|\le XT^{-0.04}\) contribute \(O(X^4
T^{-0.04})\) by absolute values, including this factor. For the remaining
pairs the \(p\)-sum lies in an interval where both \(w(p,q)\) and \(w(p,q')\)
are at least \(1/h_0\). More explicitly, writing \(Z_{pq}=b_*(h(p,q))\exp(\pm
iT F(w(p,q)))\), we bound the square of the left side of~\eqref{eq:bilinear}
by
\[
  O(X)\sum_{q,q'}\left|\sum_{X\le p\le 2X}
  Z_{pq}\overline{Z_{pq'}}\right|.
\]
The inner sum runs over all integers. Indeed, Cauchy--Schwarz was applied on
the full interval, with prime support encoded in \(u_p\). The remaining
weights have bounded variation since \(h\) is monotone and \(h^{1/2}
b_\pm(h)\) has bounded variation.

For real \(p,q\) in this range we have
\begin{equation}
  \partial_q\partial_p^3\{T F(w)\}
  = -\frac{6T}{q p^3}\frac{w^4}{(1+w^2)^{5/2}} .
  \tag{50}\label{eq:mixed}
\end{equation}
Indeed \(wF'(w)=2\sqrt{1+w^2}\), and three differentiations in \(p\) give
\eqref{eq:mixed}. The mixed derivative has constant sign and size comparable
to \(T h/X^4\). Between \(q\) and \(q'\) we have \(h\gg T^{-3\mu}\) and \(h\le
h_0\). Thus the absolute value of the third derivative of the differenced
phase in \(p\) lies between \(T^{-0.56}\) and \(T^{-0.49}\) for large \(T\),
since \(X=T^{1/2+\mu}\).

One application of~\eqref{eq:difference} at scale \(X\) with \(J=\lfloor
T^{0.05}\rfloor\) leads to second derivatives of absolute value between
\(T^{-0.56}\) and \(T^{-0.44}\). The bound \eqref{eq:second} divided by \(X\)
is \(O((T^{-0.44}+X^{-1})T^{0.28})\). Thus the original \(p\)-sum is \(O(X
T^{-0.025})\) uniformly on subintervals. Summation by parts followed by the
outer square root proves~\eqref{eq:bilinear}.

For each \(c\) there are at most \(c\) residue classes, canceling the
prefactor \(1/c\) in~\eqref{eq:integral}.
Combining~\eqref{eq:residue}--\eqref{eq:bilinear}, including the error
integrals and the identity contribution, we obtain
\[
  \left\|\sum_p\eta_p\mathcal{U}_{lp^2}\right\|_2^2
  \ll X+X^2 T^{3\mu}(T^{-1/2-0.01}+T^{-1})\ll X .
\]
Substitution in~\eqref{eq:amplifier} proves~\eqref{eq:short}. This argument
requires neither pointwise bounds on the Hecke parameters nor a lower bound
for a symmetric-square value.

\section{The upper cusp and the final exponents}\label{sec:end}

Let \(y\ge P^{2+\alpha_0}\). The terms in~\eqref{eq:fourier} with \(2\pi
|n|y>2T\) contribute \(O(e^{-c_2 T})\) for an absolute \(c_2>0\). Indeed
\eqref{eq:strip} gives \(|c_n|\ll (T+|n|)^{1/2}\) individually. Half the
exponential decay in~\eqref{eq:bessel} accounts for the threshold. The
remaining geometric tail also absorbs \(\sqrt{y}\). For the other terms let
\(M=T/(\pi y)\). We may suppose that \(M\ge1\), since otherwise this sum is
empty. By \eqref{eq:bessel},
\begin{equation}
  \sum_{1\le |n|\le M}|B_T(2\pi |n|y)|^2
  \ll y^{-1}+T^{-2/3}.
  \tag{51}\label{eq:spacing}
\end{equation}
On each side of the maximum at \(u=T\) of the squared majorant, one term is
bounded by its maximum and the rest by its integral divided by the spacing
\(2\pi y\). That integral over \(0<u\le2T\) is bounded.

If \(y\le T^{1-\mu}\), then \(M\le T^{3/4}\), and Cauchy--Schwarz
with~\eqref{eq:mean} and~\eqref{eq:spacing} gives
\begin{equation}
  |\phi(z)|^2\ll_\epsilon T^\epsilon
  (T y^{-1/2}+T^{1/3} y^{1/2}).
  \tag{52}\label{eq:cusp}
\end{equation}
The first term is at most \(P^{5-\xi-\alpha_0/2}\) and the second at most
\(T^{5/6-\mu/2}\). If \(y>T^{1-\mu}\), then \(M\le T^\mu\).
Applying~\eqref{eq:short} term by term to the sum of squares of the
coefficients and then \eqref{eq:spacing}, we find
\begin{equation}
  |\phi(z)|^2\ll_\epsilon T^\epsilon
  yM T^{1/2-\mu}(y^{-1}+T^{-2/3})
  \ll_\epsilon T^{5/6-\mu+\epsilon}
  \tag{53}\label{eq:transition}
\end{equation}
when the sum is nonempty, with exponentially small tails understood. In
particular this includes a single Fourier mode at the turning point.

For bounded \(T\) the same separation of variables gives a uniform bound
without large-parameter estimates. For \(T\) in a fixed bounded interval, the
asymptotic for \(B_T(u)\) at infinity following \eqref{eq:fourier} is uniform
by dominated convergence and the bound \(|e^{iTv}-1|\le |Tv|\). We fix a
sufficiently large \(U\). Integrating the single term of frequency \(n\) over
the strip \(U\le2\pi |n| y\le 2U\) gives \(|c_n|^2\ll 1+|n|\) by the
multiplicity bound and the uniform positive lower bound on this fixed
interval. Exponential decay and boundedness on compact argument ranges
therefore bound the series uniformly on \(y\ge\sqrt{3}/2\). The lower bound
for \(\lambda_\phi\) in Section~\ref{sec:fourier} suffices here.

Finally, \eqref{eq:bulk} and Section~\ref{sec:orbits} bound the squared norm
in their ranges by \(O_\epsilon(P^{5-\xi+\epsilon}
+P^{5-\xi/2-b/2+\epsilon})\). The desired exponent for the squared norm in
powers of \(P\) is \((6-\xi)(5/6-4\delta)\). Its margins over these two
exponents, before the loss of \(\epsilon\), are
\[
  \xi/6-4\delta(6-\xi)>0,\qquad
  b/2-\xi/3-4\delta(6-\xi)>0 .
\]
The margins in~\eqref{eq:cusp}--\eqref{eq:transition} are larger. Choosing the
finitely many \(\epsilon\)-losses sufficiently small gives
\(\|\phi\|_\infty\ll T^{5/12-2\delta}\) for large \(T\) and hence
\eqref{eq:main} for \(\lambda_\phi=1/4+T^2\). This proves the theorem of
Section~\ref{sec:intro} uniformly on the closed fundamental region. \qed

\section*{Author contributions}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}